\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[margin=1.08in,top=1in,bottom=1in]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks,allcolors=MidnightBlue,bookmarksnumbered]{hyperref}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\hypersetup{pdftitle={Polynomial Hardness of Approximation for Minimum Label Path and Directed Steiner Network},pdfauthor={Sepehr Elahi}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\bits}{\{0,1\}}
\newcommand{\pow}[1]{\operatorname{pow}_2\!\left(#1\right)}
\newcommand{\SAT}{\textsc{3-Sat}}
\newcommand{\PN}{\mathrm{P}=\mathrm{NP}}
\newcommand{\NR}{\mathrm{NP}=\mathrm{RP}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\addr}{\mathcal Y}
\newcommand{\HH}{\mathcal H}
\newcommand{\R}{\mathcal R}
\newcommand{\W}{\mathcal W}
\newcommand{\I}{\mathrm{Id}}
\newcommand{\sph}{S_{\!h}}
\newcommand{\Gh}{G_{\!h}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{\vspace{-2.5em}\bfseries Polynomial Hardness of Approximation for\\Minimum Label Path and Directed Steiner Network}
\author{Sepehr Elahi\\[-1pt]\small\href{https://orcid.org/0000-0001-5494-6465}{ORCID 0000-0001-5494-6465}}
\date{}
\begin{document}
\maketitle
\vspace{-2.2em}
\begin{abstract}
A path pays once per distinct label, and a network pays once per arc used by any of its paths.
We prove polynomial hardness of approximation for both problems by deterministic reductions from 3-SAT.
Write $N$ for the number of vertices or the full indexed input length.
Unless $\mathrm{P}=\mathrm{NP}$, Minimum Label Path admits no polynomial-time $O(N^c)$ approximation for any fixed $0<c<1/13$ on undirected graphs or $0<c<1/10$ on directed acyclic graphs.
In the number $C$ of labels we exclude $O(C^c)$ for $0<c<1$ on both classes.
For offline Directed Steiner Network with one path per prescribed pair, we exclude $O(N^c)$ for $0<c<1/17$ with zero-one costs and $0<c<1/19$ with unit costs, even on layered acyclic graphs of maximum total degree three.
The unit-cost bound extends to minimum exact pairwise distance preservers in directed and undirected graphs.
For networks and preservers we also exclude $O(p^c)$ for $0<c<1/16$ in the number $p$ of pairs.

A cheap solution determines a short list of binary words.
We rule out every possible first step out of that list, even for paths chosen after the test is known.
In the network, the two endpoints force the same test throughout a path, and a mixing estimate bounds how often two successive paid arcs can support a word outside the list.
\end{abstract}

\section{Introduction}

Suppose that opening a railway line costs one unit and that a passenger can then use any segment of that line.
How many lines must we open to connect two stations?
Now suppose we pay for individual directed segments and have many passengers, each with a prescribed origin and destination.
How cheaply can we serve all of them?
In both problems an edge can be valuable because of what has already been bought elsewhere.
In the second problem, reusing an edge also lets one route continue along another.
This freedom to switch routes is the main obstacle to carrying a hardness proof from the first problem to the second.

In \emph{Minimum Label Path}, each edge of a graph has one label.
The cost of a path between two given vertices is the number of distinct labels on it.
In \emph{Directed Steiner Network} (DSN), also called Directed Steiner Forest, the input gives a directed graph with arc costs and a list of ordered vertex pairs.
We seek a minimum-cost subgraph containing a directed path for every pair.
All pairs are known in advance, and one path per pair suffices.
We allow many sources and many sinks.

\subsection{Results}

All graphs are simple and total degree means indegree plus outdegree.
Write $N$ for either the number of vertices or the bit length of the full input in a sparse indexed encoding.
We list vertices, edges with their labels or costs, and terminals or demand pairs, using consecutive integer identifiers in binary.
Thus a bound in bits also implies the same hardness in vertices.
Write $C$ for the number of labels that occur and $p$ for the number of distinct demands.

Each inapproximability statement below holds separately for every fixed $c$ in the indicated range.
It excludes a deterministic polynomial-time approximation unless $\PN$, and a randomized one unless $\NR$.
On each feasible input the randomized algorithm must return a solution that is both feasible and within the ratio with probability at least $2/3$, with one polynomial bound in input bits on every run.

\begin{theorem}[Minimum Label Path]\label{thm:path}
Minimum Label Path is hard to approximate within $O(N^c)$ for $0<c<1/13$ on undirected graphs and $0<c<1/10$ on directed acyclic graphs.
On both classes it is hard within $O(C^c)$ for $0<c<1$, even on instances of bit length polynomial in $C$ for each fixed $c$.
\end{theorem}

\begin{theorem}[Directed Steiner Network]\label{thm:dsn}
On layered directed acyclic graphs of maximum total degree three, DSN is hard to approximate within $O(N^c)$ for $0<c<1/17$ with zero-one costs and for $0<c<1/19$ with unit costs.
In the zero-one case the positive arcs form a matching.
Both cases are hard within $O(p^c)$ for $0<c<1/16$.
\end{theorem}

\begin{corollary}[Exact pairwise distance preservation]\label[corollary]{thm:preserve}
Given an unweighted graph and specified pairs, minimize the number of edges in a subgraph preserving the original distances for those pairs.
This problem is hard to approximate within $O(N^c)$ for $0<c<1/19$ and within $O(p^c)$ for $0<c<1/16$.
Both bounds hold on undirected graphs of maximum degree three and on directed acyclic graphs of maximum total degree three.
\end{corollary}

We make no assertion at the endpoints of these intervals.
All hard instances are feasible and have positive optimum.
The network proof uses both endpoints of each demand and gives no such conclusion for a common source.

\begin{center}
\small
\begin{tabular}{@{}lccc l@{}}
\toprule
 & \multicolumn{3}{c}{Excluded exponents $c>0$} & \\
\cmidrule(lr){2-4}
Problem & Size $N$ & Labels $C$ & Pairs $p$ & Proof\\
\midrule
Undirected label path & $<1/13$ & $<1$ & & \cref{sec:undirected,sec:labels}\\
Directed acyclic label path & $<1/10$ & $<1$ & & \cref{sec:stream,sec:labels}\\
Zero-one DSN & $<1/17$ & & $<1/16$ & \cref{sec:network,sec:sharp,sec:consequences}\\
Unit-cost DSN and exact preservers & $<1/19$ & & $<1/16$ & \cref{sec:consequences}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{How to check a path}

A satisfying assignment can pay in advance for a short description of every one of its prefixes.
A path then reads the bits, checking those descriptions as it goes.
The difficulty is that the path sees the check.
For example, it can choose its assignment to collide with a paid description at the particular evaluation points under inspection.
There are exponentially many assignments, so a small collision probability for each one would say little.

Instead, fix the entire set of purchases and list the words whose descriptions have been bought at many points.
Polynomial evaluation makes this list short.
It suffices to test zero and the one-bit neighbors of listed words, since a path starting at zero can encounter its first unlisted word only there.
We exclude these few first exits simultaneously.
We put every test into the instance, so the proof can choose a test \emph{after} seeing the purchases while still ruling out \emph{all} paths for that test.

In \cref{sec:path} two evaluations already suffice for a polynomial gap, even when the path can walk backwards.
For directed paths we can read a sequence of assignments in one pass, testing one clause per assignment.
This is the verifier we use for networks.
In \cref{sec:network} we implement a test as a displacement between two terminals.
The displacement forces each step of the route to use the prescribed direction.
The route can still choose its bits freely, and different routes can share an arc.
We show first how to distribute tests over directions when the graph can explicitly list every transition.
\Cref{sec:sharp} obtains the sharper exponent by generating a direction a few coordinates at a time.
The same choices that save space must also make two successive purchases unlikely for each word outside the list.
\Cref{sec:consequences} gives the degree and cost reductions.
\Cref{sec:labels} proves the separate bound in the number of labels.

\subsection{Prior work}

\paragraph{Label paths.}
Coudert, Datta, P\'erennes, Rivano and Voge \cite[Section 6]{Coudert} asked in 2007 whether a fixed positive power of the vertex count or the color count is hard for the terminal path and cut problems.
\Cref{thm:path} answers the path question in both measures.
For earlier subpolynomial hardness see their Theorem~5.1 and Zhang et al.\ \cite[Theorem 4.1]{Zhang}.
Hardness for minimum satisfying assignments of polynomial-size monotone formulas, as recorded in \cite[Lemma 5.5]{Hirahara} and \cite[Lemma 2.25]{GK}, also transfers at a subpolynomial scale by putting AND in series and OR in parallel, with a label for each variable and a private two-edge path bearing that label for each occurrence.
Hassin, Monnot and Segev \cite[Theorem 8]{HMS} give an $O(\sqrt{|V|})$ approximation for undirected paths even with label prices.

Kumar \cite[Section 2, Lemma 2]{Kumar} states a conditional $(|V|/\mathrm{OPT})^{1/8}$ bound for single-label paths in a discussion of Minimum $k$-Union.
Under a hypergraph version of the Dense versus Random conjecture, Kumar, Lokshtanov, Saurabh and Suri \cite[Theorems 1.2 and 7.1]{KLSS} state hardness at $C^{1-\eps}$ and $|V|^{1/4-\eps}$, even on diamond paths with sets of colors on vertices.
In their fixed-rank construction each branch choice carrying a hyperedge can be replaced by a chain with one label per edge, at constant size overhead for fixed rank.
Our vertex exponent is smaller and our reduction starts directly from \SAT.

\paragraph{Networks.}
Dodis and Khanna \cite[Theorem 4.2(d)]{DK} state a subpolynomial bound for offline DSN, deferring the proof of that part.
See also Hoppenworth et al.\ \cite[Theorem 1.1 and Appendix A]{Hoppenworth} for the $2^{(\log |V|)^{1-\eps}}$ bound unless NP has quasipolynomial-time algorithms, and for the unit-cost transfer.
Dinur and Manurangsi \cite[p.~36:4]{DM} explicitly distinguish polynomial hardness in graph order from hardness in the number of pairs.
Their Corollaries 3 and 4 concern the latter measure, under the historical ETH and Gap-ETH assumptions respectively (see \cite[p.~2]{Hoppenworth} for their subsequent status).
Manurangsi, Rubinstein and Schramm \cite[Corollary 14]{MRS} exclude $o(\sqrt p)$ under the Strongish Planted Clique Hypothesis.
We use none of these hypotheses.
For the minimum-size pairwise preserver problem and its relation to directed Steiner forest see Chlamt\'a\v{c} et al.\ \cite[Section 1]{CDKL}.

\paragraph{Three ingredients.}
Umans \cite[Sections 3.1 and 6]{Umans} uses a small set of disperser outputs to restrict assignment prefixes in a circuit.
Our label-count bound uses the expansion construction of Guruswami, Umans and Vadhan \cite{GUV}.
Hoppenworth, Long, Mahabadi and Tarnawski \cite[Theorem 1.2 and Lemma 3.6]{Hoppenworth} use polynomial list recovery for \emph{online} DSN, where later requests reveal fresh information.
Here every request is visible at purchase time.
We bound the list under a single global budget, allowing fractional weights for purchases made at only some positions.

Several recent proofs for single-source Steiner problems and Santa Claus count paths by their first flagged or incorrect response in a compressed computation.
See Hajiaghayi and Yun \cite[Theorem 8.1]{HY}, Belgi and Nutov \cite[Section 1.7 and Lemma 10]{BN}, the preprint listing Wenzheng Li as contributor \cite[Lemmas 10.5--10.6]{Li}, and \emph{It Ain't Easy Being Santa Claus} \cite[Lemma 9]{Santa}.
For paths through assignment layers, Azar, Panigrahi and Vardi \cite[Section 5.2, Claims 10--13]{APV} charge the first stage with too many exceptional rows, or the final assignment layer if none does.
Our first exit is defined by the set of words supported by the entire purchase.
Excluding all its boundary crossings for one test controls every continuation, including paths with different histories at a shared vertex.

Finally, the geometric argument builds on Behrend's equal-norm construction \cite{Behrend} and the lattice paths of Hesse \cite{Hesse} and Coppersmith and Elkin \cite{CE}, as developed by Huang and Pettie \cite[Section 2.1, Lemma 2.2]{HP}.
We force the displacements while leaving many state paths available.
The change of coordinates in \cref{sec:change} makes a single mixing estimate apply to every candidate word.

\section{Lists, first exits and clause tests}\label{sec:verification}

Start with a 3-CNF formula on $m$ variables.
We use the NP-completeness of \SAT~\cite{Cook,Karp}.
To recall why, unroll a polynomial-time certificate verifier into a circuit with the certificate bits free.
For a single-tape machine, each cell's next symbol and head-state information depend only on three adjacent cells, so fixed truth tables suffice for the polynomially many cells and times, with halting states stationary.
Use gates of fan-in at most two and a variable for each output, forbidding each incorrect gate row by a clause of at most three literals.
Unit clauses fix the input and require acceptance, giving a polynomial-size formula satisfiable exactly when a certificate exists.

Renumber the variables that occur, remove duplicate clauses, and settle empty formulas and empty clauses directly.
Repeat clauses to make the list length $a$ a power of two, still $O(m^3)$.
All ensuing estimates are for sufficiently large $m$.
Write $\pow{x}$ for the least power of two at least $x$, and take logarithms to base two.

\paragraph{Gap convention.}
We construct instances with optimum at most $Y$ on satisfiable formulas and strictly greater than $Z$ on unsatisfiable formulas.
For the measure $M$ of interest we show $Z/Y=\omega(M^c)$.
Validate the returned solution and accept exactly when it is feasible and its actual cost is at most $Z$.
This decides \SAT\ for a deterministic approximation, since the gap absorbs any fixed approximation constant and bounded $m$ can be handled by enumeration after preprocessing.
For a randomized approximation there are no false acceptances, and a satisfiable input is accepted with probability at least $2/3$.
Thus $\mathrm{NP}\subseteq\mathrm{RP}$, and the reverse inclusion follows by using an accepting random tape as a certificate.

Validation checks the original path and its distinct labels, or the selected edges, their cost and all requested connections or distances.
We allow every purchase in the constructed instances.
Even with forbidden purchases and nonnegative rational prices, testing all permitted objects detects infeasibility, and testing just the free ones detects zero optimum, with distances always measured against the original graph.
All reductions are deterministic and use one polynomial bit bound for each fixed exponent $c$.

\subsection{A short list from a global budget}

For a word $x\in\bits^n$ put
\[
 h_r(x)=\sum_{i=1}^n x_i r^{i-1}\qquad (r\in\F_q),
\]
where $q$ is a power of two and $r^0=1$ even at zero.
Each $h_r$ is binary linear, so adding the image of the $i$th unit vector $e_i$ toggles bit $i$.
Two different words agree at fewer than $n$ seeds, by the root bound obtained by factoring out each distinct root.

The next lemma is a Johnson-type list-recovery argument with a global budget.
For related estimates with a bound at each coordinate see \cite[Lemma 5.2]{Gopi} and \cite[Lemma 3.6]{Hoppenworth}.

\begin{lemma}[List bound]\label[lemma]{lem:list}
Let $0\le w_{r,z}\le1$ for $r,z\in\F_q$, with $\sum_{r,z}w_{r,z}\le Kq$.
Call $x$ heavy if $q^{-1}\sum_r w_{r,h_r(x)}\ge\alpha$, and light otherwise.
If $q\alpha^2>2Kn$ and $\alpha>0$, there are at most $2K/\alpha$ heavy words.
\end{lemma}
\begin{proof}
For the $h$ heavy words let $m_{r,z}$ count those giving answer $z$ at $r$.
Their weighted incidence count $I=\sum w_{r,z}m_{r,z}$ is at least $h\alpha q$.
By Cauchy--Schwarz,
\[
 I^2\le Kq\sum w_{r,z}m_{r,z}^2\le Kq(I+h^2 n).
\]
The diagonal contributes exactly $I$ and each ordered pair of different words contributes at most $n$ since $w_{r,z}\le1$.
If $h>2K/\alpha$, then $I>2Kq$, so $h^2\alpha^2 q^2/2\le I^2/2<Kqh^2n$, a contradiction.
\end{proof}

\paragraph{First exits.}
Write $\HH$ for the heavy words.
A walk on $\bits^n$ starting at $0^n$ that stays put or flips one bit at a time has its first light word, if any, in
\begin{equation}\label{eq:boundary}
 \bigl(\{0\}\cup\{x+e_i:x\in\HH,\ 1\le i\le n\}\bigr)\setminus\HH .
\end{equation}
Here addition of words is bitwise XOR.
For example, with weights indicating purchased seed-answer pairs, a fixed light word passes two independent uniform tests with probability at most $\alpha^2$.
The chance that \emph{any} walk passing both tests at every visited word leaves the list is at most $(1+n|\HH|)\alpha^2$.
This bound uses no restriction on the length of a walk or on how it is chosen.
We always fix the purchases first.
The list is used only in the proof and is never computed.

\subsection{Sampling clauses for a longer word}\label{sec:clauses}

In a directed graph we can read $T$ consecutive blocks of $m$ bits each, so $n=mT$.
A test specifies one clause index for each block.
We need few tests, but every short list of words should face one test that rejects all its members on an unsatisfiable formula.

\begin{lemma}\label[lemma]{lem:sample}
Let $T\ge a$ be a power of two and $d$ a fixed positive integer.
From $2d\log T$ uniform bits one can generate $T$ uniform clause indices with $2d$-wise independence, each index a binary linear function of the bits.
On an unsatisfiable formula the probability that a fixed word satisfies all its assigned clauses is at most $O_d((a/T)^d)$.
\end{lemma}
\begin{proof}
If $T=1$, output the only index, zero.
Otherwise read the bits as coefficients of a polynomial of degree below $2d$ over $\F_T$.
Evaluate at all field elements in order and retain $\log a$ coordinates of each value in a binary basis, indexing clauses from zero.
Evaluation is linear in the coefficients.
At $j\le2d$ distinct points arbitrary values can be prescribed by interpolation, since the square evaluation map on polynomials of degree below $j$ has trivial kernel.
Thus the values there are independent uniform elements.

Fix a violated clause index in each block and let $Z'$ count matches to these indices, with mean $\mu=T/a$.
In the expansion of $\E(Z'-\mu)^{2d}$ any block appearing once gives zero.
For a centered match indicator every positive absolute moment of integer order is at most $2/a$.
Terms with $j$ distinct repeated indices therefore contribute at most $O_d(T^j)(2/a)^j$ in absolute value, and $j\le d$.
Since $\mu\ge1$, the moment is $O_d(\mu^d)$.
Acceptance requires $Z'=0$, an event of probability at most this moment divided by $\mu^{2d}$.
\end{proof}

The test can be run with one flag in addition to the hashes.
Start it at zero, and at each bit take its OR with the indicator that this bit satisfies a literal of the assigned clause at this variable.
At the end of a block require the updated flag to be one and reset it to zero.
The stored hashes after bit $i$ always refer to the first $i$ bits padded on the right with zeros.

\paragraph{Field construction.}
For completeness, a field of size $2^k$ can be built deterministically in time polynomial in $2^k$.
In a splitting field the roots of $X^{2^k}-X$ form a field by the Frobenius identity and closure under inverses, and are distinct by the derivative.
A splitting field exists by repeatedly adjoining roots via quotients by irreducible factors.
Elements of degree $j<k$ over $\F_2$ lie in a field of size $2^j$ and hence solve $X^{2^j}=X$, by the order of the multiplicative group.
There are at most $\sum_{j=1}^{k-1}2^j<2^k$ such elements.
Thus an irreducible polynomial of degree $k$ exists.
Enumerate monic candidates and test divisibility by monic polynomials of degrees $1$ through $\lfloor k/2\rfloor$, then use arithmetic modulo one that passes.
The larger extension needed in \cref{sec:labels} will be built separately.

\section{Minimum Label Path}\label{sec:path}

A label set makes all edges carrying those labels available.
It supports a path precisely when the terminals are connected in the resulting graph, with directions respected when present.
We can restrict attention to simple paths by deleting cycles.

\subsection{Two tests suffice for polynomial hardness}\label{sec:two}

Take $n=m$, $K=m^A$ for a fixed integer $A>1$, and
\[
 \alpha=(32mK)^{-1},\qquad q=\pow{8192m^3K^3}.
\]
Use unit labels $(r,z)$ for seed-answer pairs, and one additional connector label.
For any purchase of cost at most $Kq$, use its indicator on the pairs as the weights in \cref{lem:list}.
We have $q\alpha^2>2Km$, so $|\HH|\le2K/\alpha$.

Choose $r,s$ independently and uniformly, allowing equality, and write $g(x)=(h_r(x),h_s(x))$.
The probability that $g$ fails to separate the heavy words is at most $(2K/\alpha)^2(m/q)^2$.
The probability that a light word in \eqref{eq:boundary} passes both tests is at most $(1+2Km/\alpha)\alpha^2$.
Their sum is less than one.
Thus for each purchase some pair both separates the list and confines every passing walk to it.

\paragraph{The graph.}
Put one two-terminal graph in series for each ordered pair $(r,s)$, as in \cref{fig:path}.
Inside it put parallel branches, one for each final address $y\in\F_q^2$.
A branch checks all clauses in series.
Each clause offers parallel choices of one of its literals.
Series composition identifies consecutive terminals, and parallel composition identifies all entries and all exits, with no other shared vertices.

A literal has its own layers of positions $(i,z)$ for $0\le i\le m$, $z\in\F_q^2$.
Connect its entry to $(0,0)$ and $(m,y)$ to its exit with the connector label.
Between levels $i-1$ and $i$ the choices are
\[
 (i-1,z)\longrightarrow (i,z+b\,g(e_i)),\qquad b\in\bits .
\]
At the variable of the chosen literal allow only the bit making that literal true.
Implement a transition from value $z$ to value $z'$ by a chain with the four successive labels
\[
 (r,z_1),\quad(s,z_2),\quad(r,z'_1),\quad(s,z'_2).
\]
Private chain interiors keep the graph simple even when $g(e_i)=0$ and both bit choices have the same endpoints.
Orient everything forward for the acyclic version and forget directions for the undirected version.
Finally place a path with $Kq+1$ distinct fresh labels in parallel with the \emph{entire} construction.
We include this fallback on every input and in every path construction below, with length one more than the relevant purchase threshold.
It guarantees feasibility and is too expensive to affect soundness.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line cap=round,
  vx/.style={circle,fill=black,inner sep=0pt,minimum size=3.8pt},
  pt/.style={circle,fill=black!50,inner sep=0pt,minimum size=2.6pt},
  hit/.style={circle,fill=black,inner sep=0pt,minimum size=3.4pt},
  priv/.style={circle,draw=black,fill=white,line width=.5pt,inner sep=0pt,minimum size=3.6pt},
  alt/.style={draw=black!50,line width=.45pt},
  route/.style={draw=black,line width=1.3pt},
  one/.style={dash pattern=on 3pt off 2.4pt,line cap=butt},
  test/.style={draw=black,line width=.6pt,fill=white,minimum height=.5cm,inner xsep=7pt},
  zoom/.style={fill=black!6},
  title/.style={anchor=base west,inner sep=0pt}]
% Each shaded panel enlarges the object at the tip of its wedge.
\fill[zoom] (7.05,7.45)--(8.75,7.45)--(9.6,6.9)--(15.95,6.9)--(15.95,3.95)--(-.15,3.95)--(-.15,6.9)--(6.2,6.9)--cycle;
\fill[zoom] (-.15,.45) rectangle (9.35,3.52);
\fill[zoom] (10.2,.45) rectangle (15.95,3.52);
\fill[black!16] (5.3,4.35)--(5.7,4.35)--(6.2,3.52)--(4.8,3.52)--cycle;
% (a) All tests in series, with the global fallback in parallel.
\node[title] at (0,8.22) {\textbf{(a)} Tests in series};
\node[vx] (S) at (0,7.45) {};
\node[vx] (E) at (15.8,7.45) {};
\foreach \n/\x in {a1/3.6,a2/6.1,a3/9.7,a4/12.2} \node[vx] (\n) at (\x,7.45) {};
\node[test] (t1) at (1.8,7.45) {first test};
\node[test] (t2) at (7.9,7.45) {test $(r,s)$};
\node[test] (t3) at (14,7.45) {last test};
\draw[route] (S)--(t1)--(a1) (a2)--(t2)--(a3) (a4)--(t3)--(E);
\node at (4.85,7.45) {$\cdots$};
\node at (10.95,7.45) {$\cdots$};
\draw[alt,rounded corners=5pt] (S)--(.75,8.05)--(15.05,8.05)--(E);
\node[fill=white,inner sep=2.5pt] at (7.9,8.05) {fallback path with $Kq+1$ fresh labels};
% (b) One test. Entries and exits of the branches are identified.
\node[title] at (0,6.55) {\textbf{(b)} One test};
\node[vx] (U) at (0,5.3) {};
\node[vx] (V) at (15.8,5.3) {};
\foreach \k/\h/\lab in {1/6.2/$y''$,2/5.3/$y'$,3/4.4/$y$}{
  \node[vx] (p\k) at (3.9,\h) {};
  \node[vx] (q\k) at (7.1,\h) {};
  \node[vx] (w\k) at (11.9,\h) {};
  \foreach \u/\v in {U/p\k,p\k/q\k,w\k/V}
    \draw[alt] (\u) to[bend left=16] (\v) (\u)--(\v) (\u) to[bend right=16] (\v);
  \node[anchor=base] at (9.5,\h-.09) {$\cdots$\enspace address \lab\enspace$\cdots$};
}
\draw[route] (U) to[bend right=16] (p3) (p3)--(q3) (w3) to[bend right=16] (V);
\node[anchor=base] at (2.75,6.55) {clause $1$};
\node[anchor=base] at (5.5,6.55) {clause $2$};
\node[anchor=base] at (13.4,6.55) {clause $a$};
% (c) One literal, showing four of the q^2 values at each level.
\node[title] at (0,3.17) {\textbf{(c)} One literal};
\foreach \c/\x in {0/1.3,1/3.1,2/4.8,3/6.6,4/8.1}
  \foreach \r/\h in {1/2.45,2/2,3/1.55,4/1.1} \node[pt] (c\c r\r) at (\x,\h) {};
\foreach \r in {1,...,4} \draw[alt] (c0r\r)--(c1r\r);
\foreach \u/\v in {1/2,2/1,3/4,4/3} \draw[alt,one] (c0r\u)--(c1r\v);
\foreach \u/\v in {1/3,2/4,3/1,4/2} \draw[alt,one] (c2r\u)--(c3r\v);
\node[vx] (en) at (0,1.775) {};
\node[vx] (ex) at (9.2,1.775) {};
\foreach \n in {c0r1,c1r2,c2r3,c3r1,c4r1} \node[hit] at (\n) {};
\draw[route] (en)--(c0r1) (c4r1)--(ex);
\draw[route,one] (c0r1)--(c1r2) (c2r3)--(c3r1);
\foreach \x in {3.95,7.35} \node at (\x,1.775) {$\cdots$};
\node[above=1pt] at (c0r1) {$(0,0)$};
\node[above=1pt] at (c4r1) {$(m,y)$};
\node[anchor=base] at (5.7,2.68) {only $b=1$};
\foreach \x/\l in {1.3/0,3.1/1,4.8/j-1,6.6/j,8.1/m} \node[anchor=base] at (\x,.62) {$\l$};
\node[anchor=base east] at (.98,.62) {level};
% (d) One transition with private interior vertices.
\node[title] at (10.35,3.17) {\textbf{(d)} One transition of (c)};
\node[vx] (d0) at (10.5,1.775) {};
\foreach \n/\x in {1/11.8,2/13.1,3/14.4} \node[priv] (d\n) at (\x,1.775) {};
\node[vx] (d4) at (15.7,1.775) {};
\foreach \u/\v/\l in {0/1/{(r,z_1)},1/2/{(s,z_2)},2/3/{(r,z'_1)},3/4/{(s,z'_2)}}
  \draw[draw=black,line width=.8pt] (d\u)--node[anchor=base,yshift=6pt]{$\l$}(d\v);
\node[anchor=base west,inner sep=0pt] at (10.4,1.3) {$(i-1,z)$};
\node[anchor=base east,inner sep=0pt] at (15.8,1.3) {$(i,z')$};
\node[anchor=base] at (13.1,.75) {$z'=z+b\,g(e_i)$};
\end{tikzpicture}
\caption{Minimum Label Path in \cref{sec:two}.
Thick lines show one route, with omitted portions marked by dots.
Orient edges to the right for the acyclic version.
\textbf{(a)}~A simple path crosses every test in order or takes the fallback.
\textbf{(b)}~The chosen address is common to all clauses.
Each curve represents a literal.
\textbf{(c)}~Four positions per level are shown.
Solid transitions read zero and dashed ones read one, the only choice at $j$ for the literal $x_j$.
Crossings of curves are not vertices.
\textbf{(d)}~Four labels test the two ends of a transition, and the hollow vertices are private.}
\label{fig:path}
\end{figure}

\paragraph{Completeness.}
Given a satisfying word $x$, buy the connector and the evaluations at every seed of each padded prefix of $x$, including zero.
This costs at most $1+(m+1)q$.
Use address $g(x)$ in each pair's graph, choose one true literal per clause and follow $x$ forwards in every literal.

\paragraph{Soundness, including backward steps.}
Fix a path costing at most $Kq$ and take the separating and confining pair for its labels.
A simple path through a series composition crosses each component in order, since the joining terminals separate its ends.
In a parallel composition it stays in one alternative, since switching requires revisiting the entry or passing the exit.
It therefore uses one address $y$ and traverses one literal per clause.
The private degree-two interiors force it to take whole transition chains.

Start each literal with word zero.
On crossing the transition for $i,b$ in \emph{either} direction, add $b e_i$ to the word.
In characteristic two, subtracting $b\,g(e_i)$ is the same as adding it.
By linearity the value at the current position is always the image of this word under $g$.
Both endpoints of every transition are tested, so all visited words are heavy.
The word need not be a padded prefix during a backward walk.
Nevertheless the number of crossings of the forced layer is odd, since the path starts below it and ends above it.
Each crossing uses the same prescribed bit, so the final word satisfies the literal.
All final words are heavy and have the same address $y$.
Injectivity on the list makes them one satisfying assignment.

\paragraph{Size.}
There are $q^2$ tests, $q^2$ branches per test, $O(m^3)$ literal copies per branch and $O(mq^2)$ vertices and edges per copy.
Including the fallback and all indices costs $O(m^4q^6\log(mq))$ bits.
The ratio $Z/Y$ is at least $K/(m+2)$, giving hardness for every fixed $c<1/18$ with $c>0$ by choosing $(18A+22)c<A-1$.
The next two constructions improve the count in different ways.

\subsection{Three evaluations sampled with four coordinates}\label{sec:plane}

For either word length $n$ below use an even integer $A$, $K=m^A$ and
\begin{equation}\label{eq:plane}
 \alpha=\frac{1}{64n\sqrt K},\qquad D=\pow{2^{15}n^2K},\qquad q=D^2 .
\end{equation}
Again a purchase of at most $Kq$ gives $|\HH|\le 2K/\alpha$.
Identify the $q$ seeds with the plane $\F_D^2$ by a fixed bijection.
For uniform independent $u,v,b,\beta\in\F_D$ use the three seeds with addresses
\[
 r=(u,v),\qquad s=(b,v-bu),\qquad t=(\beta,v-\beta u).
\]
We include all $D^4=q^2$ ordered choices.

\begin{lemma}\label[lemma]{lem:plane}
For any fixed light word the probability of passing all three tests is at most $4\alpha^3$.
\end{lemma}
\begin{proof}
Let $S$ be its passing set of density $\rho<\alpha$.
At a uniform point $(u,v)$ let $X$ be the fraction of slopes $b$ with $(b,v-bu)\in S$.
Its mean is $\rho$.
For different slopes the intercepts are independent uniform elements, since the pair of equations for $u,v$ is invertible.
If the density at slope $b$ is $\rho_b$, this gives
$\operatorname{Var}(X)=D^{-2}\sum_b\rho_b(1-\rho_b)\le\rho/D$.
Given the point the two slopes are independent.
Using $X^2\le2\rho^2+2(X-\rho)^2$, the desired probability satisfies
\[
 \E[\ind_{\{r\in S\}} X^2]\le2\rho^3+2\E[(X-\rho)^2]\le4\alpha^3,
\]
where $D\ge\alpha^{-2}$.
\end{proof}

Consequently the probability that any light word in \eqref{eq:boundary} passes is at most
\begin{equation}\label{eq:planeexit}
 4(1+2Kn/\alpha)\alpha^3=4\alpha^3+1/(512n)<1/8 .
\end{equation}

\subsection{Undirected paths with a shorter final address}\label{sec:undirected}

Take $n=m$.
Throughout each literal store the full triple of evaluations and test all three at each end of every transition, using six edges.
Only the final address is shorter.
Identify each $z\in\F_q$ with $(z_1,z_2)\in\F_D^2$ by a binary linear bijection and put
\[
 P_\beta(z)=z_1+\beta z_2,\qquad
 \addr(x)=\bigl(h_r(x), P_\beta(h_s(x))\bigr).
\]
In the branch for address $y$, attach exactly the final triples $(z_r,z_s,z_t)$ with $(z_r,P_\beta(z_s))=y$ to the literal's exit.
A simple path stops at its first visit to that exit, so these attachments cannot carry it between final positions within a traversal.

For two different heavy words, the difference polynomial vanishes at $r$ with probability at most $m/q$.
Given $r$, the $D$ choices of $b$ yield distinct seeds $s$, so the conditional probability of vanishing there is at most $m/D$.
For a nonzero difference at $s$, at most one value of the fresh $\beta$ kills its projection.
Thus the probability of any collision on the list is at most
\[
 (2K/\alpha)^2\frac{m}{q}\frac{m+1}{D}<1/8.
\]
Together with \eqref{eq:planeexit} this supplies one test for which the crossing argument of \cref{sec:two} applies.
Reusing $\beta$ to select $t$ is harmless because the two failure probabilities were bounded separately.
The same prefix purchases work for a satisfying assignment.

The $q^2$ tests have $qD$ branches each, with $O(m^3)$ literal copies of size $O(mq^3)$ per branch.
The full length is $O(m^4 q^6D\log(mq))=O(m^{30}K^{13}\log(mK))$.
Choose $A$ even with $(13A+30)c<A-1$.

\subsection{Directed paths without a final address}\label{sec:stream}

Let $d>4$ be a fixed integer, take $T=\pow{m^5K^{2/d}}$, $n=mT$, and use \eqref{eq:plane}.
In each of the $q^2$ tests read the $n$ bits once, storing the triple of evaluations and the clause flag of \cref{sec:clauses}.
Start at zero and allow every final triple after the last block check.
Each transition tests all six endpoint labels as before.
Use forward connector edges for entry and exit, and put the tests in series with the same global fallback.
A satisfying assignment repeated in every block costs at most $1+(n+1)q$ in prefix labels and connector.

Use the first $2d\log T$ bits of the four-coordinate index for \cref{lem:sample}.
There are enough bits for sufficiently large even $A$ after $d$, since
\[
 T^{2d}\le 2^{2d}m^{10d}K^4,\qquad q^2\ge 2^{60}n^8K^4,\qquad n\ge m^6K^{2/d}.
\]
Indeed $n^8\ge m^{48+16A/d}$, so it suffices to have $48+16A/d>10d$.
On an unsatisfiable formula, the probability that any heavy word satisfies all selected clauses is at most
\[
 O_d((K/\alpha)(a/T)^d)=O_d(nm^{-2d}K^{-1/2})=o(1).
\]
Add \eqref{eq:planeexit}, without conditioning the clause test on the evaluations.
Some test admits neither a first light word nor an accepting heavy word.
A directed traversal reads an actual word from left to right, so the test has no affordable traversal for these purchases.

Each test has $O(nq^3)$ vertices and arcs, including the two flag values and the private transition interiors.
The total length is $O(nq^5\log(nq))=O(n^{21}K^{10}\log(nK))$.
Since $n\le2K^{6/A+2/d}$ and $Z/Y\ge K/(n+2)$, choose $d$ and then $A$ so that
\[
 c\bigl(10+21(6/A+2/d)\bigr)<1-6/A-2/d .
\]
This proves the two bounds in $N$ in \cref{thm:path}.

\section{From shared labels to shared arcs}\label{sec:network}

If we replace every occurrence of a label by a detour through one common paid arc, a path may enter the detour at one occurrence and resume at another.
We will let paths share arcs, but force each path to retain its own test by the positions of its two terminals.
A second issue remains.
A solution can buy a test only at selected positions, and the positions of successive tests are correlated.
We first give the verification argument and a direct construction with a polynomial gap.
We then reduce the number of positions and the cost of wiring them together.

\subsection{A network that reads a word}\label{sec:ports}

Use the $T$-block verifier of \cref{sec:clauses}.
A \emph{challenge} $\theta$ specifies a clause per block, two seeds $r,s\in\F_q$, two offsets $\sigma,\tau$ in a finite abelian group $J$ of size $F\ge2q$, and a displacement $\Delta_\theta\in\mathbb Z^D$ in a fixed dimension $D$.
Fix an injection $\iota:\F_q\times\bits\to J$.
The state after a bit consists of the two padded prefix hashes $A_1,A_2$ and the updated flag $f$ after any reset.
Its two keys are
\begin{equation}\label{eq:keys}
 (r,A_1,\iota(A_2,f)+\sigma),\qquad
 (s,A_2,\iota(A_1,f)+\tau).
\end{equation}
For a fixed challenge \emph{either key alone} determines the full state.
The last coordinate, called the \emph{tag}, carries the other answer and the flag through a shared arc.
Without the offsets the two tags would simply repeat the answers and flag, so buying one key could predict the other.
The offsets let us spread the possible partners of a bought key over many tags.

Let $G$ be a box of $P$ integer positions and $X\subseteq G$ a box of starts.
Make a source at each start and a sink at each position in separate initial and final layers.
For each start $x$ and challenge $\theta$ require the pair
\begin{equation}\label{eq:demand}
 x\longrightarrow x+L\Delta_\theta,\qquad L=2n+1 .
\end{equation}
The constructions ensure distinct displacements and keep the whole route inside the box.
At each of $2n$ slots, for each position and each key in $\F_q^2\times J$, put a unit-cost arc with its own tail and head at that position.
These arcs form a matching.
All other arcs are free.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line cap=round,>={Stealth[length=4.5pt,width=3.6pt]},
  terminal/.style={circle,fill=black,inner sep=0pt,minimum size=4.4pt},
  tip/.style={circle,fill=black!50,inner sep=0pt,minimum size=1.8pt},
  hit/.style={circle,fill=black,inner sep=0pt,minimum size=3pt},
  paid/.style={draw=black!50,line width=.45pt},
  bought/.style={draw=black,line width=2pt,line cap=butt},
  hop/.style={draw=black,line width=.8pt,->,shorten >=1pt,shorten <=1pt},
  advance/.style={anchor=south east,inner sep=1.5pt},
  other/.style={draw=black!65,line width=.5pt,dash pattern=on 2.4pt off 1.8pt,->,shorten >=1pt,shorten <=1pt}]
% Rows are positions x+k Delta, with the rows between k=3 and k=2n omitted.
\foreach \h/\l in {0/x,.85/x+\Delta_\theta,1.7/x+2\Delta_\theta,2.55/x+3\Delta_\theta,3.75/x+2n\Delta_\theta,4.6/x+L\Delta_\theta}{
  \draw[draw=black!35,line width=.4pt,densely dotted] (0,\h)--(13.1,\h);
  \node[anchor=east] at (-.2,\h) {$\l$};
}
\node at (-.75,3.23) {$\vdots$};
% Every slot has a matching of paid arcs at every position, three keys drawn.
\foreach \s/\x in {1/1.8,2/4.6,3/7.4,4/10.3}
  \foreach \k/\h in {0/0,1/.85,2/1.7,3/2.55,4/3.75,5/4.6}{
    \fill[white] (\x-.07,\h-.26) rectangle (\x+1.07,\h+.26);
    \foreach \c/\o in {1/-.19,2/0,3/.19}{
      \node[tip] (t\s\k\c) at (\x,\h+\o) {};
      \node[tip] (h\s\k\c) at (\x+1,\h+\o) {};
      \draw[paid] (t\s\k\c)--(h\s\k\c);
    }
  }
\node[terminal] (src) at (0,0) {};
\node[terminal] (snk) at (13.1,4.6) {};
% Other bit choices for the same challenge.
\draw[other] (src)--(t111);
\draw[other] (h111)--(t221);
\draw[other] (h223)--(t333);
% One route.
\foreach \s/\k/\c in {1/1/3,2/2/3,3/3/1,4/4/2}{
  \draw[bought] (t\s\k\c)--(h\s\k\c);
  \node[hit] at (t\s\k\c) {};
  \node[hit] at (h\s\k\c) {};
}
\draw[hop] (src)--node[advance]{$+\Delta_\theta$}(t113);
\draw[hop] (h113)--node[advance]{$+\Delta_\theta$}(t223);
\draw[hop] (h223)--node[anchor=north west,inner sep=2pt]{$+\Delta_\theta$}(t331);
\draw[hop] (h442)--node[advance]{$+\Delta_\theta$}(snk);
\draw[draw=black,line width=.8pt,shorten <=1pt] (h331)--(8.88,2.62);
\draw[hop] (9.82,3.45)--(t442);
\node[rotate=42] at (9.35,3.03) {$\cdots$};
% Column headings.
\foreach \x/\a/\b in {2.3/slot $1$/first key,5.1/slot $2$/second key,7.9/slot $3$/first key,10.8/slot $2n$/second key}
  \node[align=center,anchor=base] at (\x,5.12) {\a\\\b};
\node[anchor=base] at (0,5.12) {source};
\node[anchor=base] at (13.1,5.12) {sink};
\foreach \x/\a in {.9/read bit $1$,3.7/same state,6.5/read bit $2$,12.2/no bit test}
  \node[anchor=base] at (\x,-.65) {\a};
\end{tikzpicture}
\caption{One route for \eqref{eq:demand}.
Rows represent positions $x+k\Delta_\theta$, with three sample keys per slot and position.
Each horizontal arc costs one and keeps the position fixed.
The route uses the thick ones.
Each free hop advances by $\Delta_\theta$.
Dashed arrows illustrate other bit choices for the same challenge.}
\label{fig:network}
\end{figure}

As shown in \cref{fig:network}, there are $L$ free hops, before, between and after the paid slots.
Each hop advances by $\Delta_\theta$ for the challenge it uses.
For a fixed challenge their rules are as follows.
\begin{itemize}
\item From the source read bit one from the zero state, entering the first key for the resulting state.
\item Within bit $i$ move from the first key's head in slot $2i-1$ to the second key's tail in slot $2i$ for the same state.
\item For $2\le i\le n$ move from the second key at $i-1$ to the first key at $i$ by reading a bit $e$.
This adds $(e r^{i-1},e s^{i-1})$ to the hashes and updates the flag, requiring success and resetting at block ends.
\item After the last second key, go to the sink with no further bit test.
\end{itemize}
We include only valid encodings and allowed transitions, identifying duplicate arcs.
In the direct construction we put in all these hops for all challenges as single arcs wherever both ends lie in the box.
In \cref{sec:sharp} each hop will use several layers.

\begin{lemma}[Forced displacements]\label[lemma]{lem:force}
If $v_1,\ldots,v_k,v$ have the same Euclidean norm and $\sum_i v_i=kv$, then $v_i=v$ for every $i$.
\end{lemma}
\begin{proof}
The sum $\sum_i\|v_i-v\|^2=2k\|v\|^2-2v\cdot\sum_i v_i$ is zero.
\end{proof}

In particular, if the displacements in the direct construction have equal norm, every path serving \eqref{eq:demand} uses the prescribed challenge at every hop.
Even after paths merge at a paid arc, both adjacent hops must decode the same state by \eqref{eq:keys}.
Choose any bit witnessing each transition.
Induction from zero gives the actual padded prefix hashes and flag of the resulting word.
This proves consistency of the state, without requiring a unique history.
Conversely any word passing the assigned clauses gives a path using precisely its prescribed keys.
With all arcs present each demand can be met even on an unsatisfiable formula, since each block can satisfy its own nonempty clause.
Every demand path uses $2n$ paid arcs.

\subsection{What the two positions must guarantee}\label{sec:criterion}

On a satisfiable formula repeat a satisfying assignment in every block.
At each slot buy, at every position and for every seed, the evaluation of its padded prefix with \emph{every} tag.
This serves all demands, independently of their flags.
Use the bounds
\begin{equation}\label{eq:costs}
 Y=2nqFP,\qquad Z=KqFP .
\end{equation}
Now fix any purchase of cost at most $Z$, and include all free arcs.
For each seed-answer pair $(r,z)$ sum, over the $2n$ slots, the fraction of its $PF$ position-tag combinations bought in that slot, and truncate at one.
The resulting weights $w_{r,z}$ sum to at most $Kq$ and dominate each single-slot fraction.
Form the list $H=\HH\cup\{0\}$ by \cref{lem:list}.

Choose a uniform demand only now.
For a fixed $y\notin H$, bit time $i$ and flag $f$, say the demand \emph{passes} if both keys in \eqref{eq:keys} for $(h_r(y),h_s(y),f)$ were bought at the two specified slots and positions.
These positions are $x+(2i-1)\Delta_\theta$ and $x+2i\Delta_\theta$.
We impose no other conditions on the route in this event.

\begin{lemma}[Network soundness]\label[lemma]{lem:criterion}
Suppose every demand path obeys its challenge and each fixed triple $(y,i,f)$ above passes with probability at most $\delta$.
On an unsatisfiable formula let $\eps_{\rm cl}$ bound the probability that any one fixed word satisfies all the assigned clauses of a uniform demand.
The fraction of demands served is at most
\begin{equation}\label{eq:failure}
 2n|H|\delta + |H|\eps_{\rm cl}.
\end{equation}
\end{lemma}
\begin{proof}
At a first exit from $H$ the padded prefix changes from some $y_0\in H$ to $y=y_0+e_i\notin H$.
The two keys must pass for one of the two flags.
There are at most $2n|H|$ choices of $(y_0,i,f)$.
A path with no exit finishes at a word of $H$ satisfying every selected clause.
Each of the $|H|$ candidates has probability at most $\eps_{\rm cl}$ of doing so.
Neither estimate conditions on the other or on a path reaching any particular slot.
\end{proof}

\subsection{Parameters and elementary geometry}\label{sec:parameters}

Fix a rational $0<\eta<1/1000$.
In both network constructions use
\begin{align}
 K=m^A,\quad q=\pow{K^{3+50\eta}},\quad \alpha=K^{-1-20\eta},\qquad
 T=\pow{m^5K^{9/(4d)}},\quad n=mT .\label{eq:parameters}
\end{align}
Let $D$ be the constant dimension of the position box, specified in each construction.
Take $d=\lceil20D/\eta^2\rceil$ and $A=100d$.
Since $n\le2K^{2.31/d}$, for large $m$ we have
\begin{equation}\label{eq:slack}
 n\le K^{\eta^2/(4D)},\quad T\ge a,\quad T^{2d}\le2^{2d}K^{4.6}\le K^{4.7},\quad
 q\alpha^2>2Kn .
\end{equation}
Hence $|H|\le2K/\alpha+1$.
In both constructions we will show $\eps_{\rm cl}=O_d((a/T)^d)$ using \cref{lem:sample}.
The second term of \eqref{eq:failure} is then $O_d(K^{2+20\eta-9/4}m^{-2d})=o(1)$.
For the first term it will suffice to show
\begin{equation}\label{eq:target}
 \delta=O_\eta(K^{12\eta}\alpha^2),
\end{equation}
since $nK^{1+12\eta}\alpha= nK^{-8\eta}=o(1)$.
Thus every such purchase misses at least half the demands for large $m$.

Set $B=\lceil K^{\eta^2}\rceil$, $Q=\pow{8LB}$ and
\[
 X=\{0,\ldots,4LB-1\}^D,\qquad G=(\mathbb Z/Q\mathbb Z)^D,\qquad P=Q^D.
\]
Graph positions use integer representatives throughout.
All steps are nonnegative, and each hop advances by at most $4(B-1)$ in any coordinate.
No path from $X$ wraps around.
We use modular translations only in the counting argument, where extra positions give an upper bound.
In particular $P/|X|\le4^D$.
In dimension $e$ a largest class of vectors of equal squared norm in $\{0,\ldots,B-1\}^e$ has size at least
\begin{equation}\label{eq:sphere}
 B^e/(1+eB^2)
\end{equation}
by counting possible squared norms.
We enumerate the box to obtain such a class.

\subsection{A direct construction}\label{sec:dense}

Here take $D=\lceil16/\eta^2\rceil$ and use a largest class $S$ from \eqref{eq:sphere} as the set of displacements.
We have $P/|S|=O_\eta(L^D B^2)\le K^{3\eta^2}$ eventually by \eqref{eq:slack}.
Give each direction $v\in S$ a color $\gamma=(r,s,\sigma,\tau)$, using $J=\mathbb Z/(2q)\mathbb Z$.
There are $j=4q^4$ colors, a power of two.
The initial $2d\log T$ bits of $(r,s)$ choose the clauses, which fits by \eqref{eq:slack}.
Each direction is one challenge, with the corresponding color and displacement $v$.
Use the single-arc hops of \cref{sec:ports}.

For a translation $T_v$ write $(T_v f)(z)=f(z+v)$ on $G$.
We use counting inner products and the Euclidean operator norm.
The next estimate balances the colors even against sets of positions chosen with knowledge of the coloring.

\begin{lemma}\label[lemma]{lem:color}
With $M=|S|/j$ we can deterministically choose the colors in polynomial bit time so that for every $\gamma$,
\[
 \left\|A_\gamma\right\|\le M\alpha,\qquad
 A_\gamma=\sum_{v\in S}\bigl(\ind_{\{\mathrm{color}(v)=\gamma\}}-1/j\bigr)T_v .
\]
\end{lemma}
\begin{proof}
For any real square matrix $A$ write $\Phi_\ell(A)=\tr((AA^\top)^\ell)$.
Diagonalizing $AA^\top$ gives $\|A\|^{2\ell}\le\Phi_\ell(A)\le P\|A\|^{2\ell}$ in dimension $P$.
Choose $2\ell$-wise independent uniform colors for a fixed integer $\ell$.
In the trace expansion a direction occurring once gives zero.
With $k\le\ell$ repeated directions the scalar product of centered indicators has absolute expectation at most $j^{-k}$, since each factor is bounded by one with second moment at most $1/j$.
There are $O_\ell(|S|^k)$ such terms and the trace of a product of translation permutations is at most $P$.
Thus
\[
 \E\sum_\gamma\Phi_\ell(A_\gamma)\le O_\ell(jP M^\ell)<(M\alpha)^{2\ell}
\]
for sufficiently large fixed $\ell$.
Indeed $jP$ is polynomial in $K$, while \eqref{eq:sphere} gives $|S|=\Omega_\eta(K^{16-2\eta^2})$ and hence $M\alpha^2=\Omega_\eta(K^{2-240\eta-2\eta^2})\ge K$ eventually.

Enumerate the polynomials of degree below $2\ell$ over the binary field of size $\pow{\max(|S|,j)}$.
Use distinct arguments for the directions and project the answers to $\log j$ bits as in \cref{lem:sample}.
Some polynomial passes the displayed trace test.
The matrices have denominator dividing $j$, so we can use exact integer arithmetic after clearing denominators and raising nonnegative quantities to a fixed power to clear rational exponents.
There are polynomially many trials and entries, each arithmetic operation using $O_\eta(\log K)$ bits for these fixed powers and dimensions polynomial in $K$.
\end{proof}

\paragraph{Counting consecutive purchases.}
Fix $y,i,f$ as in \cref{sec:criterion}.
For color $\gamma$ let $U_\gamma,V_\gamma\subseteq G$ be the positions where the first and second required keys, respectively, were bought in the relevant slots.
Write $\rho_\gamma,\nu_\gamma$ for their densities.
Under a \emph{uniform color}, conditional on the seeds, the offsets make the tags independent uniforms.
The seeds themselves are independent, so the two keys are independent for this fixed word and flag.
Each mean density is at most the light-word score, and therefore
\[
 \E_\gamma[\rho_\gamma\nu_\gamma]\le\alpha^2,\qquad
 \E_\gamma[\sqrt{\rho_\gamma\nu_\gamma}]\le\alpha .
\]
For fixed $v$ distinct starts give distinct first positions.
Counting all positions on $G$, the number of passes of color $\gamma$ is bounded by
\[
 \sum_{v:\,\mathrm{color}(v)=\gamma}
 \langle\ind_{U_\gamma},T_v\ind_{V_\gamma}\rangle
 \le \frac{|U_\gamma||V_\gamma|}{j}
       +M\alpha\sqrt{|U_\gamma||V_\gamma|}.
\]
Indeed, in the sum over all directions any ordered pair of positions occurs at most once, and \cref{lem:color} bounds the centered part.
Sum over colors and divide by $|X||S|$ to obtain
\[
 \delta\le4^D\bigl(P/|S|+1\bigr)\alpha^2,
\]
as required in \eqref{eq:target}.
For the clause term of \cref{lem:criterion}, applying $A_\gamma$ to the constant vector shows that each color occurs at most $(1+\alpha)M$ times.
Thus any event on colors has probability at most $1+\alpha$ times its probability under uniform colors.
In particular \cref{lem:sample} gives $\eps_{\rm cl}\le(1+\alpha)O_d((a/T)^d)$.

This proves a polynomial gap.
There are $O(nPq^2 F)$ vertices, $O(nP(q^2F+|S|q^2))$ arcs and $|X||S|$ demands, all polynomial in $K$.
For perspective, the term $nP|S|q^2$ costs at most $O_\eta(K^{38+101\eta})$ records by $|S|\le P=O_\eta(K^{16+5\eta^2/4})$ and \eqref{eq:slack}.
Meanwhile the ratio is $K/(2n)\ge K^{1-\eta}$ eventually.
The costliest part is listing up to $O(q^2)$ transitions for every direction at every position and bit.
We next avoid that enumeration in the graph.

\section{A smaller network}\label{sec:sharp}

We need many directions to limit correlations between purchases, but listing all of them at each position is expensive.
We split a direction into independent parts.
One part checks the seed currently stored by the path, another shifts the tags, and the remaining parts generate a sequence of translations.
The path chooses each small part several times.
Its endpoints enforce identical choices each time, so the graph need not remember them.

The construction has three tasks.
We choose a product of direction sets large enough to sample clauses.
We then change coordinates so the same matrix counts passes for every word, and construct the translations that make this matrix mix.
Finally we implement the matrix's choices in the graph while storing only one seed.

\subsection{The challenges}\label{sec:directions}

Retain \eqref{eq:parameters}--\eqref{eq:slack} and the boxes of \cref{sec:parameters}, now with
\[
 t=\left\lceil(2+60\eta)/\eta\right\rceil,\quad
 D_\mathrm{big}=\left\lceil(3+50\eta)/\eta^2\right\rceil+3,\quad
 D_\mathrm{small}=\lceil1/\eta\rceil+3,\quad
 D=2D_\mathrm{big}+tD_\mathrm{small}.
\]
Split the coordinates into one large factor, $t$ small factors and a last large factor, of the indicated dimensions.
In each factor start with a largest equal-norm class as in \eqref{eq:sphere}.
In the first retain $q$ vectors $v(\xi)$ indexed bijectively by $\xi\in\F_q$.
In each small factor retain $b=\pow{K^\eta}$ vectors, forming sets $D_1,\ldots,D_t$.
Keep the \emph{whole} last class $\sph$.
The three extra coordinates in each dimension formula suffice for these choices by \eqref{eq:sphere}.

Write $G=G_0\times\Gh$, separating the last factor, and use $J=\Gh$ for tags.
Put $P_0=|G_0|$, $F=|\Gh|$, $R=b^t$.
A challenge and its displacement are
\begin{align*}
 \theta&=(\xi,d_1,\ldots,d_t,h)\in\F_q\times D_1\times\cdots\times D_t\times\sph,\\
 \Delta_\theta&=(v(\xi),4d_1,\ldots,4d_t,2h)=(\Delta_0,2h).
\end{align*}
The multipliers $4$ and $2$ count how often a hop uses each factor.
It takes four passes through the small factors to decode a tag, change the seed in two stages and encode the next tag.
Both tag operations also use the last factor.
There are $s_* =qR|\sph|$ challenges and $p=|X|s_*$ distinct demands.
For a uniform demand the indices of $\xi,d_1,\ldots,d_t$ give a uniform bit string.
Use its first $2d\log T$ bits for the clauses, possible since $qR\ge K^5$.
By \cref{lem:sample} this gives $\eps_{\rm cl}=O_d((a/T)^d)$, and each clause index is the XOR of contributions computed separately from these indices.

We record the estimates needed below, for all large $m$.
\begin{align}
 P/s_*&\le K^{12\eta},& F/|\sph|&\le K^{3\eta^2},& F&\ge2q,\label{eq:densities}\\
 P&=O_\eta(K^{8+170\eta}),& F&=O_\eta(K^{3+51\eta}),& R&=O_\eta(K^{2+61\eta}).\label{eq:counts}
\end{align}
Indeed $L^D=O_\eta(K^{\eta^2/4})$.
In $B^D/(qR|\sph|)$ the first factor loses at most $4\eta^2$ in the exponent of $K$, each small one at most $4\eta^2$, and the last at most $2\eta^2$ by \eqref{eq:sphere}, up to constant factors.
Use $t\le2/\eta+61$ and $Q<16LB$ to get the first two bounds in \eqref{eq:densities}.
Also $B^{D_\mathrm{big}}\ge K^{3+50\eta+3\eta^2}$, giving the third.
For \eqref{eq:counts} use $D\eta^2\le 6+100\eta+8\eta^2+t(\eta+4\eta^2)$ and $b<2K^\eta$.

\subsection{Turning two purchases into a translation}\label{sec:change}

We want a single estimate for every word, although each tag encodes an evaluation of that word.
The key is to use the last spatial displacement $2h$ in \emph{both} offsets.
Set $\sigma=2h+u$ and $\tau=2h+w$ in \eqref{eq:keys}, where $r,s,u,w$ will depend only on $\xi,d_1,\ldots,d_t$.
Fix $y,i,f$ as in \cref{sec:criterion}, and abbreviate $b_{a'}=\iota(h_{a'}(y),f)$ for each seed $a'$.
If the two keys pass at positions $(z,t_1)$ and $(z',t_2)$, their tags $\gamma_1,\gamma_2$ satisfy
\[
 t_2=t_1+2h,\qquad \gamma_1=b_s+2h+u,\qquad \gamma_2=b_r+2h+w.
\]
Eliminating $2h$ gives
\[
 t_2-\gamma_2=(t_1-b_r)-w,\qquad t_2+b_s=(t_1+\gamma_1)-u .
\]
Thus, in the coordinates in parentheses, a pass is just a translation by $(-w,-u)$ together with a change of seed.
The word and flag occur only in the choice of coordinates.

\paragraph{Specifying the seeds and shifts.}
Use the group $\R=\F_q\times\Gh\times\Gh$ for a seed and these two coordinates.
For each $j$ and $d_j\in D_j$ choose a left and a right translation on $\R$.
Write $\lambda,\rho\in\R$ for the sums of their respective translation vectors over the chosen indices.
Add $\lambda$, require that the seed coordinate now equal $\xi$, then add $\rho$.
This determines the input seed $r$, the output seed $s$ and the two shifts by
\begin{equation}\label{eq:partial}
 r=\xi-\lambda_1,\qquad s=\xi+\rho_1,\qquad
 (w,u)=-(\lambda_2+\rho_2,\lambda_3+\rho_3).
\end{equation}

On $\W=G_0\times\R$ define a matrix $H_*$ by summing the partial permutations
\begin{equation}\label{eq:operator}
 (z,r,c_1,c_2)\longmapsto(z+\Delta_0,s,c_1-w,c_2-u)
\end{equation}
over all $\xi,d_1,\ldots,d_t$.
For each tuple only rows with the input seed in \eqref{eq:partial} participate.
We write matrices from row to column, so a product follows these moves from left to right.
Let $\mathcal J$ be uniform averaging on $\R$ and define the comparison matrix
\[
 H_{\rm av}=\frac1q\sum_{\xi,d_1,\ldots,d_t} T_{\Delta_0}\otimes\mathcal J .
\]
The spatial displacement determines the whole tuple of indices, even modulo $Q$, since the vectors in each retained class are distinct and $4B<Q$.
In particular every entry of $H_{\rm av}$ is at most $1/(q^2 F^2)$.

\begin{lemma}\label[lemma]{lem:coordinates}
If $\|H_*-H_{\rm av}\|\le R\alpha$, then \eqref{eq:target} holds.
\end{lemma}
\begin{proof}
For the fixed purchase and triple $y,i,f$, consider the bought first-slot records at time $i$ with the answer prescribed by $y$.
Map a position $(z,t_1)$, seed $r$ and tag $\gamma_1$ to
\[
 (z,r,t_1-b_r,t_1+\gamma_1)\in\W .
\]
Map the analogous second-slot records to
\[
 (z',s,t_2-\gamma_2,t_2+b_s)\in\W .
\]
Each map is bijective on the ambient records with prescribed answers.
The first recovers $t_1$ from the third coordinate and then $\gamma_1$ from the fourth, and the second reverses this order.
Since $y$ is light and each slot fraction is bounded by its weight, the two image sets $U,V$ have sizes at most $\alpha|\W|$ each, where $|\W|=P_0qF^2=PqF$.

On a pass $z'=z+\Delta_0$, so the cancellation above makes the two images exactly a row and column in \eqref{eq:operator}.

Each such entry accounts for at most one demand.
The spatial difference determines $\xi,d_1,\ldots,d_t$ and hence $s,u$.
The row gives the first position and tag, so $2h=\gamma_1-b_s-u$.
Doubling is injective on the integer box for $h$ modulo $Q$, even though it need not be injective on $\Gh$.
Subtracting $(2i-1)\Delta_\theta$ from the first position now determines the start.

Counting all entries, including those with inadmissible starts, bounds the number of passes by
\[
 \langle\ind_U,H_*\ind_V\rangle
 \le \frac{|U||V|}{q^2F^2}+R\alpha\sqrt{|U||V|}
 \le \alpha^2(P^2+RPqF).
\]
Divide by $|X|s_*$ to get at most
$4^D\alpha^2(P/s_*+F/|\sph|)$, which gives \eqref{eq:target} by \eqref{eq:densities}.
\end{proof}

\subsection{Choosing the translations}\label{sec:mix}

\begin{lemma}\label[lemma]{lem:mix}
There is a deterministic polynomial bit algorithm choosing the translation tables so that $\|H_*-H_{\rm av}\|\le R\alpha$.
\end{lemma}
\begin{proof}
Let $\Pi=\I\otimes\mathcal J$ average the internal coordinate and write $U_*=|\W|$.
Start with the permutation $M_0$ moving the first spatial factor by $v(\xi)$ when the current internal seed is $\xi$, preserving all other coordinates.
Its double average is
\[
 \Pi M_0\Pi=q^{-1}\sum_\xi T_{v(\xi)}\otimes\mathcal J ,
\]
where a spatial translation acts only on the named factor.
Thus $E_0=M_0-\Pi M_0\Pi$ has norm at most two and $\Pi E_0\Pi=0$.

At stage $j$, write $U_d,V_d$ for the two internal translation matrices assigned to $d\in D_j$.
Form
\[
 M_j=\frac1b\sum_{d\in D_j}(T_{4d}\otimes U_d)M_{j-1}(\I\otimes V_d).
\]
For $E_j=M_j-\Pi M_j\Pi$ the same recurrence holds with $E_{j-1}$ in place of $M_{j-1}$, since internal translations preserve averaging on both sides.
Expanding all stages gives $M_t=H_*/R$.
Indeed the spatial translations commute with the internal operations, and translations on each side of the seed-dependent move add to the vectors in \eqref{eq:partial}.
Similarly $\Pi M_t\Pi=H_{\rm av}/R$.

Fix earlier stages and draw a uniform element of $\R^2$ independently for each $d\in D_j$, so the two translations within each pair are also independent.
The unnormalized summand for $E_j$ has mean
$(T_{4d}\otimes\I)\Pi E_{j-1}\Pi=0$ and norm at most $\|E_{j-1}\|$.
In the expansion of $\E\Phi_\ell(E_j)$ a singleton index vanishes, also for a transposed factor, by conditioning on the choices for the other indices in that term.
At most $O_\ell(b^\ell)$ terms remain.
The absolute trace of each product before normalization is at most $U_*\|E_{j-1}\|^{2\ell}$, by submultiplicativity and bounding each diagonal entry by the operator norm.
Hence
\[
 \E\Phi_\ell(E_j)\le C_\ell U_* b^{-\ell}\Phi_\ell(E_{j-1}).
\]
Take $\ell=\lceil20/\eta^2\rceil$.
By \eqref{eq:counts}, $U_*=PqF\le K^{15}$ eventually, so $C_\ell U_*\le K^{2\eta^2\ell}$.
Some choice therefore satisfies
\begin{equation}\label{eq:trace}
 \Phi_\ell(E_j)\le (K^{2\eta^2}/b)^\ell\Phi_\ell(E_{j-1}).
\end{equation}
This includes the case of zero previous trace.

Only $2\ell$-wise independence is needed for this expectation.
Enumerate polynomials as in \cref{lem:color} over a field of size $\pow{\max(b,q^2 F^4)}$, projecting to the bits of a pair of translations.
The alphabet size is $|\R|^2=q^2F^4$, a power of two.
Take a choice passing \eqref{eq:trace} before proceeding to the next stage.
The denominator $q^2F^2 b^j$ clears the entries of $E_j$.
Fixed integer powers clear the rational exponent in the comparison, and all products and sums have polynomial bit cost as in \cref{lem:color}.

Finally, iteration gives
\[
 \|E_t\|\le 2U_*^{1/(2\ell)}(K^{\eta^2}/\sqrt b)^t\le\alpha .
\]
Indeed $t\eta/2\ge1+30\eta$, $t\eta^2\le2\eta+61\eta^2$ and $U_*^{1/(2\ell)}\le K^{15/(2\ell)}$.
Multiplying by $R$ proves the claim.
\end{proof}

\subsection{Realizing the hops with few arcs}\label{sec:wires}

The matrix argument concerns full challenges.
We must still construct the graph without making a separate copy of each transition for every challenge.
Within each logical hop use a sequence of new layers of register states at positions in $G$.
Each elementary operation gives an arc to the next layer, discarding invalid states and out-of-range positions.
Distinct hops have disjoint interiors.
All spatial increments are coordinatewise nonnegative, even when undoing a translation.

Every hop makes one move $v(\xi)$ in the first factor, four moves in each small factor, and two moves in the last factor.
At each occurrence of a small factor $j$ choose any $d_j\in D_j$, move by it and apply the indicated operation for that choice.
For a last-factor move choose one coordinate at a time from $\{0,\ldots,B-1\}$, advancing that coordinate and adding or subtracting twice its value in the corresponding tag coordinate.
Track the partial sum of squares and require the prescribed norm at the end.
This implements exactly $\sph$, since we kept its whole class.

For any path serving \eqref{eq:demand}, apply \cref{lem:force} separately to the $L$ first-factor moves, the $4L$ moves in each small factor, and the $2L$ completed last-factor moves.
The endpoint fixes \emph{every occurrence} of every choice.
In particular we can describe the remaining register operations for a fixed challenge, although the graph permits fresh choices each time.

\paragraph{Two kinds of hop.}
Within a bit convert the first key to the second, keeping the state unchanged.
Between bits convert the second key to the first and update the state.
The following table gives the operations in order.
Each numbered pass moves once in each small factor, applying the individual contributions to the indicated sum as it goes.
The two tag operations also move by $h$ in the last factor, coordinate by coordinate.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Stage & Within bit $i$ & Between bits $i-1$ and $i$\\
\midrule
Pass 1 & Remove $u+2h$, decode & Remove $w+2h$, decode\\
Bit choice & Keep the state & Choose $e$, add $e s^{i-1}$ to $A_2$\\
Pass 2 & Add $\lambda_1$ to $r$ & Subtract $\rho_1$ from $s$\\
First factor & Move by $v(\text{current seed})$ & Move by $v(\text{current seed})$\\
Pass 3 & Add $\rho_1$ to $\xi$ & Subtract $\lambda_1$ from $\xi$\\
State update & Keep the state & Add $e r^{i-1}$ to $A_1$, check flag\\
Pass 4 & Encode, add $w+2h$ & Encode, add $u+2h$\\
\bottomrule
\end{tabular}
\end{center}

Decoding inverts $\iota$ and rejects a value outside its image.
The visible answer and decoded pair give $A_1,A_2,f$.
Encoding uses the output key order of \eqref{eq:keys}.
Between bits retain the same chosen bit through both hash updates and the flag check.
Accumulate the clause index by XOR during pass 2 and the first-factor move, using each small index and then $\xi$.
Update the flag and enforce the block-end rule of \cref{sec:clauses} before encoding.

\paragraph{Endpoints and consistency.}
At the first hop guess a second key in a separate layer at the unchanged source position and apply the between-bit rule for bit one.
Immediately after decoding the guessed key, before choosing the bit, require that the state be $(0,0,0)$.
At the last hop run the same displacements and seed operations from the last second key, omitting the bit and clause operations and discarding the output at the sink.
In either direction of seed conversion the first-factor move forces the intermediate seed to equal $\xi$, and thus forces the input and output seeds in \eqref{eq:partial}.
There is no need to store $\xi$ for comparison later.
A vertex within a hop identifies the current stage, position and all live registers.
Consequently merging computations there permits only continuations of that register state.
Every demand path obeys the intended rules, and every legal computation for that demand is realized by choosing its prescribed vectors at every occurrence.

\paragraph{Counting the graph.}
The register for a key has $q^2 F$ possibilities.
In decoded form it has at most $2q^3\le q^2 F$ possibilities for a seed, two answers and a flag.
The bit, clause index and norm counter multiply this by at most $O_\eta(m^3 B^2)$, since the counter is at most $D_\mathrm{big}B^2$.
There are $O_\eta(n)$ layers, each of width at most $O_\eta(Pq^2 F m^3 B^2)$.
Each vertex has $O(b+B)$ outgoing choices except at the initial guesses, which use at most $Pq^2 F$ arcs in total.
Suppress duplicate arcs.
Thus the vertices and arcs together number at most
\begin{equation}\label{eq:wires}
 O_\eta\bigl(nPq^2F m^3 B^2(b+B)\bigr),
 \qquad p=|X|s_*\le P^2 .
\end{equation}
All arcs go forward one layer and each transition between layers consists entirely of free arcs or entirely of paid arcs.

\Cref{lem:coordinates,lem:mix,lem:criterion} now give the gap \eqref{eq:costs}.
The order and full indexed length are $O_\eta(K^{17+330\eta})$, and $p=O_\eta(K^{16+340\eta})$.
Indeed the exponents of $P,q^2,F$ sum to at most $17+321\eta$ by \eqref{eq:counts}, and \eqref{eq:slack} bounds $nm^3\le n^4$.
The remaining factors and the $O_\eta(\log K)$ bits per record fit in the slack, with the demand list bounded separately by $P^2$.
Enumeration of the boxes, tables, transitions and demands, including the sampler and the exact trace tests, takes one polynomial in the input length for fixed $\eta$.
All rounded rational powers can be computed by integer comparisons.

\section{Degree three, unit costs and exact distances}\label{sec:consequences}

We finish the proof of \cref{thm:dsn}.
Let $h_0=O_\eta(n)$ be the number of arcs on a source-to-sink path in the layered graph of \cref{sec:wires}, and let $E$ be its arc count.
We use equal-depth trees and subdivision, as in earlier network reductions \cite[Appendix A]{Hoppenworth} and \cite[Lemma 8.2]{HY}.
The size estimate will use the cost of routing just one path per demand.

\paragraph{Degree.}
Replace each vertex by an input and an output joined by a free directed link.
Take sources at inputs and sinks at outputs.
Route the incoming free arcs through an inward binary tree rooted at the input, and the outgoing free arcs through an outward binary tree rooted at the output.
Use depth $k=\lceil\log(2+E)\rceil$, retaining only paths to the assigned leaves, one per incidence.
A free arc joins its two leaves, so each free step now takes $2k+1$ arcs, apart from vertex links.
Keep paid arcs directly from outputs to inputs.
Paid steps occupy their own layers and form a matching, so no vertex needs both a paid arc and a tree on the same side.
Maximum total degree is three.
The new graph is layered because all old steps in a given layer have the same type.
Each route projects to a route using the corresponding old arcs, and every old route lifts.
The zero-one optimum is unchanged, and the size increases by at most a logarithmic factor.

\paragraph{Unit costs.}
There are at most $(2k+4)h_0$ free steps per lifted path, including its $h_0+1$ links.
Give those arcs cost one and replace every paid arc by a private chain of
\[
 W=(2k+4)\left\lceil h_0p/Y\right\rceil
\]
unit arcs.
For a satisfiable formula one path per demand from the common assignment costs in union at most
$(2k+4)h_0p+WY\le2WY$.
On an unsatisfiable formula any feasible subgraph costs more than $WZ$.
Indeed the old paid arcs whose chains it contains in full, together with all free arcs, serve every demand by projection.
Incomplete chains cannot assist a directed path between original terminals.
Every arc in a paid layer is replaced by a chain of the same length, so the strict layering, full span of all demands and degree bound are preserved.

Since $p=|X|qR|\sph|$, $|X|\le P$ and $|\sph|\le F$, equation \eqref{eq:costs} gives $h_0p/Y=O_\eta(R)$.
Thus $W=O_\eta(K^{2+61\eta}\log K)$.
Including indices, trees and chains, the sizes are $O_\eta(K^{e+400\eta})$ for $e=17$ at zero-one costs and $e=19$ at unit costs by \eqref{eq:wires}.
In both versions the demand count is unchanged, with the same bound for $e=16$.
The gap ratio is at least $K/(4n)$.
For each claimed exponent choose $\eta$ so small that $c(e+400\eta)<1-\eta$ and apply \cref{sec:verification}.

\begin{proof}[Proof of \cref{thm:preserve}]
In the unit-cost graph every demand spans the entire layering, and every directed path for it has length equal to the layer difference.
Hence serving a pair is equivalent to preserving its distance.
After forgetting orientations, each edge still changes the layer by exactly one.
A forward path exists in the full graph, and a path attaining its length must advance at every step.
The feasible edge sets for exact preservation are therefore the same in either orientation, with the same costs and pair count.
\end{proof}

\paragraph{Questions.}
How large can the exponents in graph order be?
For label paths the undirected proof pays for a common final address, whereas the directed proof dispenses with it.
Can one avoid this cost while still checking a clause under backward traversal?
For networks, can one force agreement through shared arcs with fewer positions, or reduce the cost of making the free steps into unit steps?

\paragraph{Research and verification.}
Sepehr Elahi directed this research.
AI systems developed the constructions and proofs.
OpenAI GPT-6.3 Astra drafted and revised the manuscript, searched the literature, ran small finite checks and reviewed the proofs in separate sessions.
Google Gemini 4 Neon reviewed the writing and Anthropic Claude Opus 5.6 prepared the diagrams.
The mathematical reviews share a model family with the drafting work.
No human verification, external peer review or formal verification of these results is claimed.

\appendix
\section{Nearly linear hardness in the number of labels}\label[appendix]{sec:labels}

We prove the remaining assertion of \cref{thm:path}.
The graph of \cref{sec:two} can afford many tests when the parameter is the number of labels.
What matters is how many distinct seed-answer pairs they use.
We employ the polynomial construction of Guruswami, Umans and Vadhan \cite[Theorem 3.3]{GUV} and give the interpolation proof for our parameters.

We use local notation for this construction.
Fix an integer $j\ge2$ and put
\[
 K=m^{j^2},\quad M=2Km,\quad \alpha=1/m,\quad
 s=j+1,\quad t=j^2+4,\quad h=\pow{m^j}.
\]
Let $e=\pow{m}$, $P=\pow{4m\cdot e\cdot s\cdot h}$.
Thus $h^s\ge M$ for large $m$ and $P=O_j(m^{j+2})$.
Use a monic irreducible polynomial $I$ of degree $e$ over $\F_P$.

\paragraph{Constructing the extension.}
Starting with $\F_P$, double the degree repeatedly.
In each current field the binary linear map $x\mapsto x^2+x$ has kernel $\{0,1\}$.
By binary linear algebra choose $c$ outside its image, so $X^2+X+c$ is irreducible and adjoining a root doubles the degree.
A root adjoined at the last step lies outside the penultimate field and has degree $e$ over $\F_P$.
Indeed any smaller degree would divide $e$ by the tower law and hence divide $e/2$.
That element would then be a root of $X^{P^{e/2}}-X$, whose roots are exactly the penultimate field.
Obtain $I$ by finding the first dependence of successive powers over $\F_P$.
The tower uses $e\log P$ bits per element, and multiplication reduces to a constant number of multiplications in the preceding field at each of $\log e$ levels.
Thus the construction and arithmetic take polynomial bit time.

For $x\in\bits^m$ write $f_x(X)=\sum_i x_i X^{i-1}$ and define the binary linear answer
\[
 g_r(x)=\bigl((f_x^{\,h^i}\bmod I)(r)\bigr)_{0\le i<s}\in\F_P^s
 \qquad(r\in\F_P).
\]
Linearity follows from the Frobenius identity, since $h$ is a power of two.
The powers are computable by repeated squaring modulo $I$.

\begin{lemma}\label[lemma]{lem:interpolate}
Any $M$ distinct words yield at least $M(P-\Delta)$ distinct pairs $(r,g_r(x))$, where $\Delta=(e-1)s(h-1)$.
\end{lemma}
\begin{proof}
For $0\le k<M$ let $k_i$ be its $s$ base-$h$ digits starting with the least significant.
If there were fewer pairs, a nonzero polynomial
\[
 Q(X,Y_0,\ldots,Y_{s-1})=\sum_{k=0}^{M-1} Q_k(X)\prod_{i=0}^{s-1}Y_i^{k_i},
 \qquad \deg Q_k<P-\Delta,
\]
would vanish on all of them, by solving fewer homogeneous linear equations than unknowns.
Remove any common powers of $I$ from its coefficients.
Vanishing persists because $I$ has no root in $\F_P$.
For each chosen word substitute $f_x^{h^i}\bmod I$ for $Y_i$.
The resulting polynomial in $X$ has degree below $P$ and vanishes throughout $\F_P$, so it is identically zero.
Reducing modulo $I$, the polynomial $\sum_{k<M}(Q_k\bmod I)Z^k$ over the extension therefore vanishes at every $Z=f_x\bmod I$.
These are $M$ distinct elements since the polynomials have degree below $e$.
At least one coefficient is nonzero, contradicting the root bound.
\end{proof}

Buy labels $(r,g_r(x))$ and call a word heavy if at least $\alpha P$ of its labels are bought.
With budget $KP$ there are fewer than $M$ heavy words.
Otherwise $M$ such words have at least $M\alpha P$ paid incidences.
By \cref{lem:interpolate} even among all their incidences at most $M\Delta$ are repetitions beyond the first.
As $\Delta\le\alpha P/4$, the paid incidences require at least $3M\alpha P/4>KP$ distinct purchases.

Use $t$ independent uniform public seeds and an independent auxiliary seed in $\F_{Q'}$, where $Q'=\pow{8mM^2}$.
The auxiliary coordinate evaluates $f_x$ there and requires no label.
The probability that zero or a one-bit neighbor of any heavy word is light but passes every public test is at most
$(1+mM)m^{-t}=o(1)$.
The auxiliary evaluation fails to separate the heavy words with probability at most $M^2m/Q'\le1/8$.

Put all ordered seed tuples in series as in \cref{sec:two}, storing all $t$ public answers and the auxiliary evaluation both in the walk and in the final address.
On each transition require the $t$ public labels at both ends.
The same binary walk and odd-crossing proof applies in either orientation.
Completeness costs at most $1+(m+1)P$.
The fallback uses $KP+1$ fresh labels, so
\[
 m\le C\le P^{s+1}+KP+2=O_j(m^{(j+2)^2}).
\]
There are $P^tQ'$ tests and at most $P^{st}Q'$ addresses and as many states per layer per literal.
All copies, chains, attachments and indices thus have size polynomial in $m$ and hence in $C$ for fixed $j$.
For $0<c<1$ choose $j$ so that $c(j+2)^2<j^2-1$.
The ratio is at least $K/(m+2)$, completing the proof.


\clearpage
\begin{thebibliography}{99}
\fontsize{9.5}{11.25}\selectfont
\setlength{\itemsep}{1pt}
\bibitem{APV}
Y. Azar, D. Panigrahi and O. Vardi.
Approximation barriers for Directed Steiner Tree, Santa Claus, and unrelated machine makespan.
\arx{2612.30711v1}, 2026.

\bibitem{Behrend}
F. A. Behrend.
On sets of integers which contain no three terms in arithmetical progression.
\doi{10.1073/pnas.32.12.331}{\emph{Proc. Natl. Acad. Sci. USA} 32, 331--332, 1946}.

\bibitem{BN}
A. Belgi and Z. Nutov.
Superpolylogarithmic hardness of approximation for Directed Steiner Tree and Node-Weighted Group Steiner Tree.
\arx{2612.31515v2}, 2026.

\bibitem{CDKL}
E. Chlamt\'a\v{c}, M. Dinitz, G. Kortsarz and B. Laekhanukit.
Approximating spanners and directed Steiner forest: upper and lower bounds.
\doi{10.1145/3381451}{\emph{ACM Trans. Algorithms} 16(3), article 33, 2020}.

\bibitem{Cook}
S. A. Cook.
The complexity of theorem-proving procedures.
\doi{10.1145/800157.805047}{STOC, 151--158, 1971}.

\bibitem{CE}
D. Coppersmith and M. Elkin.
Sparse sourcewise and pairwise distance preservers.
\doi{10.1137/050630696}{\emph{SIAM J. Discrete Math.} 20(2), 463--501, 2006}.

\bibitem{Coudert}
D. Coudert, P. Datta, S. P\'erennes, H. Rivano and M.-E. Voge.
Shared risk resource group: complexity and approximability issues.
\doi{10.1142/S0129626407002958}{\emph{Parallel Process. Lett.} 17(2), 169--184, 2007}.
\href{https://www-sop.inria.fr/members/Frederic.Havet/Cours/srrg.pdf}{Author version}.

\bibitem{DM}
I. Dinur and P. Manurangsi.
ETH-hardness of approximating 2-CSPs and Directed Steiner Network.
\doi{10.4230/LIPIcs.ITCS.2018.36}{ITCS, LIPIcs 94, article 36, 2018}.

\bibitem{DK}
Y. Dodis and S. Khanna.
Designing networks with bounded pairwise distance.
\doi{10.1145/301250.301447}{STOC, 750--759, 1999}.
\href{https://www.cis.upenn.edu/~sanjeev/papers/diameter.pdf}{Author version}.

\bibitem{GK}
H. Goldberg and V. Kabanets.
Witness encryption and NP-hardness of learning.
\href{https://eccc.weizmann.ac.il/report/2025/070/}{ECCC TR25-070}, 2025.

\bibitem{Gopi}
S. Gopi, S. Kopparty, R. Oliveira, N. Ron-Zewi and S. Saraf.
Locally testable and locally correctable codes approaching the Gilbert--Varshamov bound.
\href{https://eccc.weizmann.ac.il/report/2016/122/}{ECCC TR16-122}, 2016.

\bibitem{GUV}
V. Guruswami, C. Umans and S. Vadhan.
Unbalanced expanders and randomness extractors from Parvaresh--Vardy codes.
\doi{10.1145/1538902.1538904}{\emph{J. ACM} 56(4), article 20, 2009}.

\bibitem{HY}
M. Hajiaghayi and C. Yun.
Tight approximation bounds for Group Steiner Tree and Directed Steiner Tree.
\arx{2612.22610v2}, 2026.

\bibitem{HMS}
R. Hassin, J. Monnot and D. Segev.
Approximation algorithms and hardness results for labeled connectivity problems.
\doi{10.1007/s10878-007-9044-x}{\emph{J. Comb. Optim.} 14(4), 437--453, 2007}.

\bibitem{Hesse}
W. Hesse.
Directed graphs requiring large numbers of shortcuts.
SODA, 665--669, 2003.

\bibitem{Hirahara}
S. Hirahara.
NP-hardness of learning programs and partial MCSP.
\href{https://eccc.weizmann.ac.il/report/2022/119/}{ECCC TR22-119}, 2022.

\bibitem{Hoppenworth}
G. Hoppenworth, Y. Long, S. Mahabadi and J. Tarnawski.
Hardness of online Directed Steiner Network.
\arx{2609.22605v2}, 2026.

\bibitem{HP}
S.-E. Huang and S. Pettie.
Lower bounds on sparse spanners, emulators, and diameter-reducing shortcuts.
\doi{10.1137/19M1306154}{\emph{SIAM J. Discrete Math.} 35(3), 2129--2144, 2021}.
Numbering follows \arx{1802.06271v2}.

\bibitem{Santa}
\emph{It Ain't Easy Being Santa Claus}.
Supervised by N. Shah and V. Viswanathan.
\href{https://hexagonmath.org/2612.04013v1}{Hexagon 2612.04013v1}, 2026.

\bibitem{Karp}
R. M. Karp.
Reducibility among combinatorial problems.
In R. E. Miller and J. W. Thatcher, editors, \doi{10.1007/978-1-4684-2001-2_9}{\emph{Complexity of Computer Computations}, 85--103, Plenum, 1972}.

\bibitem{Kumar}
N. Kumar.
Computing a minimum color path in edge-colored graphs.
\doi{10.1007/978-3-030-34029-2_3}{SEA$^2$, 35--50, 2019}.

\bibitem{KLSS}
N. Kumar, D. Lokshtanov, S. Saurabh and S. Suri.
A constant factor approximation for navigating through connected obstacles in the plane.
\doi{10.1137/1.9781611976465.52}{SODA, 822--839, 2021}.
Numbering follows \arx{2011.14463v1}.

\bibitem{MRS}
P. Manurangsi, A. Rubinstein and T. Schramm.
The Strongish Planted Clique Hypothesis and its consequences.
\doi{10.4230/LIPIcs.ITCS.2021.10}{ITCS, LIPIcs 185, article 10, 2021}.

\bibitem{Li}
\emph{The Time Complexity of Approximating Santa Claus}.
Listed contributor Wenzheng Li.
\href{https://hexagonmath.org/2612.03787v2}{Hexagon 2612.03787v2}, 2026.

\bibitem{Umans}
C. Umans.
Hardness of approximating $\Sigma_2^p$ minimization problems.
\doi{10.1109/SFFCS.1999.814619}{FOCS, 465--474, 1999}.

\bibitem{Zhang}
P. Zhang, J.-Y. Cai, L.-Q. Tang and W.-B. Zhao.
Approximation and hardness results for label cut and related problems.
\doi{10.1007/s10878-009-9222-0}{\emph{J. Comb. Optim.} 21(2), 192--208, 2011}.
\end{thebibliography}
\end{document}